\documentclass[11pt]{article}

\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\hypersetup{pdftitle={The second-order term in Plesník's distance problem},
  pdfauthor={Obinna Okechukwu},pdfsubject={Extremal distances in graphs of prescribed diameter},
  pdfkeywords={Wiener index, average distance, diameter, shortest-path tree}}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\diam}{diam}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Ev}{\mathbb E}
\newcommand{\half}{\tfrac12}
\newcommand{\GG}{\mathcal G}
\title{The second-order term in Plesn\'ik's distance problem}
\author{Obinna Okechukwu}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Let $M(n,d)$ be the largest sum of distances over unordered pairs in a
connected graph of order $n$ and diameter $d$. Cambie determined the
order of the first correction to $dn^2/2$ in Plesn\'ik's problem. We
prove that $M(n,d)=dn^2/2-(C_d+o(d^{3/2}))n^{3/2}$ uniformly for
$d\ge6$ as $d/n\to0$, where $C_d$ is given by a finite optimization
over rooted trees. Trees attain this estimate for even $d$, and trees
rooted on a clique attain it for odd $d$. This confirms a conjecture of
Cambie, Jooken and Nadjafi-Arani to second order. As $d$ tends to
infinity, $C_d/d^{3/2}$ tends to $\sqrt{(175-\sqrt7)/756}$, the
constant previously obtained for trees. To pass from arbitrary graphs
to trees we find a set containing almost all vertices such that, for
almost all pairs, every shortest path between them leaves the set
throughout a prescribed middle portion. Internal vertices and pairs of
starting points whose paths merge then account for disjoint parts of
the distance deficit.
\end{abstract}



\section{Introduction}

How close can the average distance in a graph be to its diameter? Let
$G$ be a finite connected simple graph with the ordinary unweighted
graph distance $\dist$. Its Wiener index is
\[
 W(G)=\sum_{\{x,y\}\subseteq V(G),\,x\ne y}\dist(x,y).
\]
For integers $1\le d<n$ put
\[
 M(n,d)=\max\{W(G): |V(G)|=n,\ \diam(G)=d\}.
\]
In 1984 Plesn\'ik \cite[Theorems~2--3 and Section~3]{Plesnik} determined the minimum
under these constraints and asked about the maximum. The problem for
arbitrary graphs is recorded in \cite[Problem~5.1]{KST}. Cambie
\cite[Theorem~1.1]{Cambie} proved that for $d\ge3$ the largest
average distance has the form $d-\Theta(d^{3/2}/\sqrt n)$. Thus the
difference between $dn^2/2$ and $M(n,d)$ has order $(dn)^{3/2}$.

\begin{theorem}\label{thm:main}
There are positive constants $C_d$, given by the finite minimum
\eqref{eq:finite}, such that
\[
 M(n,d)=\frac{dn^2}{2}-\bigl(C_d+o(d^{3/2})\bigr)n^{3/2}
\]
uniformly for integers $d\ge6$ as $d/n\to0$.
\end{theorem}

A \emph{clique-rooted tree} is obtained from a forest by choosing a
root in each component and joining every pair of roots. Cambie, Jooken
and Nadjafi-Arani \cite[Conjecture~1]{CJA} conjecture that for each
fixed diameter and all sufficiently large orders a maximizer can be
chosen to be a tree if the diameter is even and a clique-rooted tree
if it is odd. For the even case see also \cite[Question~5.8]{KST}.

\begin{corollary}\label{cor:fixed}
For every fixed $d\ge6$ there are graphs $G_n$ of order $n$ and
diameter $d$ with $M(n,d)-W(G_n)=o(n^{3/2})$ as $n\to\infty$.
For even $d$ one may take trees, and for odd $d$ clique-rooted trees.
\end{corollary}

\begin{corollary}\label{cor:growing}
If $d\to\infty$ and $d=o(n)$, then
\[
 M(n,d)=\frac{dn^2}{2}-(\kappa+o(1))(dn)^{3/2},
 \qquad \kappa=\sqrt{\frac{175-\sqrt7}{756}}=0.4774744\ldots .
\]
\end{corollary}

The parity distinction is already present in the coefficient of $n^2$.
For a tree of diameter $2r+1$, the middle edge of a diametral path
separates two parts of orders $a$ and $n-a$. In each part every vertex
has distance at most $r$ from its end of the edge; otherwise its distance
to the opposite end of the diametral path would exceed $2r+1$. Thus
pairs in a part have distance at most $2r$. Even allowing the full
diameter across the edge gives
\[
 W(G)\le 2r\binom n2+a(n-a)\le (r+\tfrac14)n^2.
\]
The leading coefficient for all graphs at that diameter is
$r+\tfrac12$. A clique permits many parts, all one step apart at their
roots. The estimate leaves open whether exact maximizers have that form.

\subsection{The tree coefficients}

For fixed $r$, Cambie, Jooken and Nadjafi-Arani
\cite[Definition~10 and Theorem~11]{CJA} obtain the coefficient
$2\sqrt{\mu_r}$ of the $n^{3/2}$ deficit for trees of diameters $2r$
and $2r+1$, with leading coefficients $r$ and $r+\tfrac14$,
respectively. Their parameter $\mu_r$ is a minimum over rooted trees
with at most two children per vertex. We allow arbitrary numbers of
children. At even diameter we recover $C_{2r}=2\sqrt{\mu_r}$ for
$r\ge3$; at odd diameter the leading term and the cost at the root
both change.

The unrefereed manuscript \cite[Theorems~1.1 and~1.2]{Tree} gives
a uniform estimate for trees, including the limiting constant $\kappa$,
and a more precise expansion for fixed diameter. Its deficit at odd
diameter is measured below $(r+\tfrac14)n^2$, not below $dn^2/2$.
The quartic identity and the choice of successive binary splits in
Section~\ref{sec:limit} are due to \cite[Section~5]{Tree}. We give the
arguments for the branch problem used here, including its half-length
top edge for odd $d$. Neither the separation argument nor the estimates
for general graphs require a structural theorem about extremal trees.

\subsection{The two costs of a shortest-path tree}

Put $\delta(x,y)=d-\dist(x,y)$. It is convenient to include the
diagonal, so that the deficit for unit vertex weights is
\[
 \Delta=\frac12\sum_{x,y\in V(G)}\delta(x,y)=\frac{dn^2}{2}-W(G).
\]
Fix a destination $y$ and choose shortest paths toward $y$ that have a
common continuation once they meet. For a vertex $z$ at distance $d-i$
from $y$ there are two ways to account for a loss of distance.
The pair $z,y$ itself loses $i$. On the other hand, starting points
whose paths pass through $z$ are all within $i$ steps of $z$ and hence
within $2i$ steps of each other. If there are many separate paths, the
first cost is large. If many paths merge early, the second cost is large.

There is an obstruction to adding these estimates. The pair $z,y$
charged for using $z$ on a path to $y$ may also be a pair of starting
points whose paths to another destination merge early. Even taking a
single spanning tree would not suffice: distances can increase when
edges are deleted, and the diameter of the tree can exceed $d$.

Lemma~\ref{lem:separation} gives a single set $X$ of almost full mass
that works for all destinations together. For a typical ordered pair
of points in $X$, \emph{every} shortest path passes outside $X$ at all
the intermediate levels we use. Indeed, a return to $X$ at one of
these levels forces both ends into each of many small balls near the
middle of the path. The centers of those balls belong to a set of small
mass. Counting balls instead of paths avoids a dependence on the
number of shortest paths.

We can now choose a shortest-path tree independently for each
destination in $X$. The cost of its internal vertices uses pairs with
one end outside $X$. The cost of merging paths uses only pairs inside
$X$. After averaging over destinations, the two costs give precisely
the linear and quadratic terms of a rooted-tree optimization, with a
short interval of levels deleted at one end. Bounds on the size of an
optimal branch let us restore that interval and, in the opposite
direction, round the branch masses to construct graphs of order $n$.

\subsection{Quantitative form}

The lower estimate also holds for real vertex weights $w_x\ge1$.
Write $w(U)=\sum_{x\in U}w_x$ for a set of vertices $U$, let $n=w(V(G))$
denote total weight, and set
\begin{equation}\label{eq:deficit}
  \Delta=\frac12\sum_{x,y\in V(G)}w_xw_y\delta(x,y),
  \qquad p=\sqrt{d/n}.
\end{equation}
Vertex weights do not affect the lengths of paths. We use $n$ as an
integer order when all weights are one.

\begin{theorem}\label{thm:quant}
For $d\ge6$ and $p$ sufficiently small, every weighted graph as in
\eqref{eq:deficit} of diameter $d$ satisfies
\begin{equation}\label{eq:lower}
 \Delta\ge n^{3/2}\bigl(C_d-O(d^{3/2}p^{1/40})\bigr).
\end{equation}
For every such pair of integers $n,d$ there is a graph of order $n$
and diameter $d$, with unit weights, for which
\begin{equation}\label{eq:upper}
 \Delta\le C_dn^{3/2}+O(nd^2).
\end{equation}
The graph can be chosen to be a tree for even $d$ and a clique-rooted
tree for odd $d$. All implied constants and the threshold on $p$ are
absolute.
\end{theorem}

The exponent $1/40$ comes from balancing two errors in the separation
argument; we do not optimize it. That argument uses an integer $s\ge1$
with $8s-2\le d$, so it gives no lower bound of the form
\eqref{eq:lower} at diameters three, four or five. Section~\ref{sec:branch}
defines the coefficient. Sections~\ref{sec:separation}--\ref{sec:size}
give the lower bound, Section~\ref{sec:construction} gives the matching
graphs, and Section~\ref{sec:limit} evaluates the limit.

\section{The branch problem}\label{sec:branch}

A path from a distant starting point toward $y$ reaches level $i$ at
distance $d-i$ from $y$. Two paths meeting at that level give a deficit
of at least $d-2i$ for their starting points. To count the contribution
one level at a time, put
\[
 h=\left\lfloor\frac{d-1}{2}\right\rfloor,\qquad
 c_i=1\ (1\le i<h),\qquad c_h=\frac d2-h .
\]
The last coefficient is $1$ for even $d$ and $1/2$ for odd $d$. In
both cases
\begin{equation}\label{eq:telescope}
               2\sum_{j=i}^h c_j=d-2i\qquad(1\le i\le h).
\end{equation}
The factor two converts ordered pairs to unordered pairs in the
deficit. The upper level $h$ is the last one where the right side
is positive.

A \emph{branch} is a finite rooted tree whose root has level $h$,
whose children are one level below their parents, and whose leaves
are all at level one. Give the leaves positive real masses. At a vertex
$z$ of level $i(z)$ let $m_z$ be the sum of the leaf masses in its
subtree, and write $m$ for the root mass. For a branch put
\begin{equation}\label{eq:branch}
 A=\sum_z i(z),\qquad E=\sum_z c_{i(z)}m_z^2,\qquad
 C_d=\inf\frac{A+E}{m},
\end{equation}
where the infimum ranges over all such trees and assignments of masses.
The terms of $A$ depend only on the shape. Each level carries total
mass $m$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={font=\small},dot/.style={circle,fill,inner sep=1.6pt}]
\foreach \j in {1,2,3} \node at (0,\j) {level $\j$};
\node[dot,label=above:$a_1+a_2$] (r) at (3,3) {};
\foreach \k in {1,2} {
 \node[dot,label=right:{$a_{\k}$}] (s\k) at ({2*\k},2) {};
 \node[dot,label=right:{$a_{\k}$}] (t\k) at ({2*\k},1) {};
 \draw (r)--(s\k)--(t\k);
}
\node[anchor=west] at (5.3,2.65) {$d=8,\qquad A=3+2\cdot2+2=9$};
\node[anchor=west] at (5.3,1.92) {$E=(a_1+a_2)^2+2a_1^2+2a_2^2$};
\node[anchor=west] at (5.3,1.19) {$\min_{a_1+a_2=1}E=2$};
\end{tikzpicture}
\caption{An early split reduces the mass on both lower levels but
requires two vertices at level two. Moving this split down one level
gives $A=7$ and minimum energy $5/2$ at unit mass.}
\label{fig:branch}
\end{figure}

\subsection{Scaling and existence}

For a fixed branch shape let $R$ be the minimum energy $E$ at unit
root mass. The minimum can first be taken over the closed simplex of
leaf proportions. In fact the minimizing proportions are all positive.
For a vertex at level $i$, suppose that its children have minimum
energies $R_1,\ldots,R_j$ at mass one. If their masses are
$\lambda_1,\ldots,\lambda_j$ with sum one, then
\[
 \sum_{\ell=1}^j R_\ell\lambda_\ell^2\ge
 \left(\sum_{\ell=1}^j R_\ell^{-1}\right)^{-1}
\]
by Cauchy--Schwarz, with equality for masses proportional to $R_\ell^{-1}$.
Starting at a leaf with resistance $c_1$, induction gives the resistance
at that vertex as
\begin{equation}\label{eq:resistance}
                 c_i+\left(\sum_{\ell=1}^jR_\ell^{-1}\right)^{-1}.
\end{equation}
This resistance is positive and rational, and every child receives
positive mass. At the root it is $R$.

\begin{lemma}\label{lem:finite}
The infimum in \eqref{eq:branch} is attained. More precisely, let
$A_0=h(h+1)/2$ and $R_0=h-1+c_h$. Then
\begin{equation}\label{eq:finite}
        C_d=2\sqrt{\min_{A\le A_0R_0/c_h} A R},
\end{equation}
where the minimum ranges over branch shapes. At an optimum $A=E$ and
$m=\sqrt{A/R}$. For $d\ge6$,
\begin{equation}\label{eq:scale}
  2\sum_{i=1}^h\sqrt{i c_i}\le C_d\le 2d^{3/2}.
\end{equation}
In particular $C_d\asymp d^{3/2}$ with absolute constants.
\end{lemma}

\begin{proof}
At mass $m$ the minimum energy of a fixed shape is $Rm^2$. Minimizing
$A/m+Rm$ gives $2\sqrt{AR}$, attained at the stated mass. A single
path has costs $A_0,R_0$, and the root alone contributes $c_h$ at
unit mass. Hence $A>A_0R_0/c_h$ implies $AR>A_0R_0$. The other
shapes have bounded order since each vertex contributes at least one
to $A$. There are only finitely many such rooted trees.

The path bound gives $2\sqrt{A_0R_0}\le 2d^{3/2}$. For the lower
bound, sum
\[
 i(z)+c_{i(z)}m_z^2\ge 2\sqrt{i(z)c_{i(z)}}\,m_z
\]
over the vertices, and use the total mass at each level. Since
$c_i\ge1/2$ and $h\ge d/3$ for $d\ge6$, the lower sum has order
$d^{3/2}$.
\end{proof}

\subsection{Evaluation at small diameters}\label{sec:values}

For $d=6$ a branch consists of a root with $j\ge1$ children. Thus
$AR=(2+j)(1+1/j)=3+j+2/j$. The difference from six is
$(j-1)(j-2)/j$, giving $C_6=2\sqrt6$. For $d=8$ the two shapes
compared in Figure~\ref{fig:branch} have $4AR=72$ and $70$.

The following recurrence evaluates \eqref{eq:finite} without listing
all trees. Let $R_i(a)$ be the minimum resistance for a subtree with
root at level $i$ and level sum $a$, leaving impossible entries
undefined. The sole entry at level one is $R_1(1)=c_1$. For a root at
level $i>1$, let $Q_i(t)$ be the largest sum of reciprocals of child
resistances for a collection of children of total level sum $t$. Set
$Q_i(0)=0$. Removing one child gives, for $t>0$,
\begin{align*}
 Q_i(t)&=\max_{1\le a\le t}\{Q_i(t-a)+1/R_{i-1}(a)\},\\
 R_i(i+t)&=c_i+1/Q_i(t).
\end{align*}
Only defined terms enter the maximum; an empty maximum gives an
undefined entry. Conversely, adjoining a child of the specified cost
realizes each candidate, and \eqref{eq:resistance} yields the second
line. All entries need only be computed up to the bound on $A$ in
\eqref{eq:finite}. Thus the square of the coefficient is rational.

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrrrrrrr@{}}
\toprule
$d$&6&7&8&9&10&11&12&13&14&15&16\\
\midrule
$C_d^2$&24&54&70&126&154&243&288&418&480&660&744\\
$C_d/d^{3/2}$&.333&.397&.370&.416&.392&.427&.408&.436&.418&.442&.426\\
\bottomrule
\end{tabular}
\caption{Values from the resistance recurrence. The last row is rounded
to three decimal places.}
\label{tab:coeff}
\end{table}

The entries $C_6=2\sqrt6$ and $C_8=\sqrt{70}$ in
Table~\ref{tab:coeff} agree with the tree coefficients in
\cite[Theorem~11]{CJA} and \cite[Theorem~1.2]{Tree}. The convergence
in Corollary~\ref{cor:growing} is slow: at $d=30$ the recurrence gives
$C_{30}^2=5490$ and $C_{30}/30^{3/2}=0.451$ to three decimal places.

\section{Separating the ends from the middle}\label{sec:separation}

We return to the weighted graph of \eqref{eq:deficit}. By
\eqref{eq:scale} the desired lower bound holds whenever
$\Delta>2dn^2p$. Throughout this section assume
\begin{equation}\label{eq:small}
                 \Delta\le 2dn^2p.
\end{equation}
Choose an integer $s\ge1$ with $8s-2\le d$ and put $q=d/s$.
For a vertex $v$ let $B_j(v)$ be the closed ball of radius $j$ about
$v$. Sample $x,y$ independently, assigning each vertex $v$ probability
$w_v/n$. In particular, repeated choices are allowed.

\begin{lemma}[Separation]\label{lem:separation}
There is a set $X\subseteq V(G)$ such that, with probability at least
$1-O(q^3p^{1/10})$, the following hold together:
\begin{enumerate}
\item Both $x$ and $y$ lie in $X$, and $\dist(x,y)>d-s$.
\item On every shortest path from $y$ to $x$, the vertex at distance
$d-i$ from $y$ lies outside $X$ for each $s\le i\le h$.
\end{enumerate}
The implied constant is absolute.
\end{lemma}

A vertex $z$ well inside a shortest path sees both endpoints in its
ball of radius $d-s$. We would like this to be unlikely when that ball
has small mass. A separate probability bound for every possible $z$
would introduce the order of the graph. Instead, an offending $z$
will give at least $s$ centers $u$ near the midpoint of the path.
At each $u$ a single ball, fixed before the sampling, will contain both
endpoints. We first bound the total number of available centers.

\subsection{Two thresholds for ball mass}

Set $K=p^{-1/10}$ and $b(v)=w(B_{d-s}(v))$. Since
$\Ev\delta(x,y)=2\Delta/n^2\le4dp$, Markov's inequality gives
\begin{equation}\label{eq:markov}
  \frac{\Ev b(x)}n=\Prob\{\dist(x,y)\le d-s\}
       =\Prob\{\delta(x,y)\ge s\}\le4qp .
\end{equation}
We use two nested sets
\[
 X=\{v:b(v)\le Kpn\},\qquad U=\{v:b(v)\le K^3pn\}.
\]
The smaller cutoff controls the balls containing both endpoints;
the larger one makes the discarded weight small enough for a packing
argument. Applying \eqref{eq:markov} to the two thresholds yields
\begin{equation}\label{eq:cuts}
 \frac{w(V(G)\setminus X)}n\le\frac{4q}{K},\qquad
 \frac{w(V(G)\setminus U)}n\le\frac{4q}{K^3}.
\end{equation}
In particular, the probability that the first assertion of
Lemma~\ref{lem:separation} fails is at most $8q/K+4qp$.

\subsection{Sparse balls are rare}

The set of possible centers will be
\[
             Z=\{v:w(B_{2s}(v)\cap U)<pn/K^3\}.
\]
A small ball around any vertex contains a segment of a path. These
segments cost distance deficit even when the ball has little mass.

\begin{lemma}\label{lem:sparse}
The set $Z$ satisfies
\[
                    \frac{w(Z)}n\le\frac{8q^2+4q}{K^3}.
\]
\end{lemma}

\begin{proof}
Choose a maximal subset $Z_0\subseteq Z$ whose distinct vertices have
pairwise distances greater than $2s$. Its balls $B_s(u)$ are disjoint.
For every $u\in Z_0$ and every $y$ we claim that
\begin{equation}\label{eq:pack}
               \sum_{v\in B_s(u)}w_v\delta(v,y)\ge \frac{s^2}2.
\end{equation}
If $\dist(u,y)\ge s$, take the vertices at steps $1,\ldots,s$ on a
shortest path from $u$ to $y$. At step $j$ the distance to $y$ is at
most $d-j$, and the weight is at least one. Their total contribution
is at least $s(s+1)/2$.

If $\dist(u,y)<s$, every vertex in $B_s(u)$ has distance at most
$2s$ from $y$. At least one end of a diametral path is at distance
at least $d/2$ from $u$ by the triangle inequality. A shortest path
from $u$ to that end supplies at least $s$ vertices in $B_s(u)$.
Their contribution is at least $s(d-2s)\ge s^2/2$, proving
\eqref{eq:pack}.

Sum \eqref{eq:pack} over the disjoint balls and average with respect
to $y$. This bounds the number of balls:
\[
 |Z_0|\,\frac{s^2}2\le
 \frac1n\sum_{v,y\in V(G)}w_vw_y\delta(v,y)
 =\frac{2\Delta}n\le4dnp .
\]
Since $np^2=d$, this gives $|Z_0|\le8q^2/p$. By maximality, the
balls of radius $2s$ about $Z_0$ cover $Z$. Each contains less than
$pn/K^3$ weight in $U$. Using \eqref{eq:cuts} for the remaining
vertices gives
\[
         w(Z)\le |Z_0|pn/K^3+4qn/K^3
                    \le (8q^2+4q)n/K^3.\qedhere
\]
\end{proof}

\subsection{A restriction on the middle of a path}

When $q^2/K^3$ is small, $Z$ has small relative weight. Yet for most pairs it contains every
vertex sufficiently close to both ends. The two independent choices
of endpoints give a square in the next estimate.

\begin{lemma}\label{lem:intersection}
Except with probability at most $1/K$,
\[
                 B_{d-3s}(x)\cap B_{d-3s}(y)\subseteq Z .
\]
\end{lemma}

\begin{proof}
Let $L=w(U\cap B_{d-s}(x)\cap B_{d-s}(y))$. By independence and
the definition of $U$,
\[
 \Ev L=\sum_{v\in U}w_v\left(\frac{b(v)}n\right)^2\le nK^6p^2 .
\]
If $u$ lies in both balls of radius $d-3s$, its entire $2s$-ball lies
in both balls of radius $d-s$. Thus $u\notin Z$ would imply
$L\ge pn/K^3$. The probability of this event is at most
$K^9p=1/K$.
\end{proof}

\subsection{Counting midpoint balls, not paths}

For each $u\in Z$ fix the largest ball centered at $u$ of integer
radius in $[0,d]$ and weight at most $Kpn$. Denote it by $D_u$, taking
$D_u=\varnothing$ if there is no such radius. These sets depend on
the graph and not on the sampled pair or its paths.

\begin{lemma}\label{lem:midpoint}
Suppose $\dist(x,y)>d-s$ and
$B_{d-3s}(x)\cap B_{d-3s}(y)\subseteq Z$.
If some shortest path from $y$ to $x$ contains a vertex $z\in X$
at distance $d-i$ from $y$ for some $s\le i\le h$, then
\[
                 \bigl|\{u\in Z:x,y\in D_u\}\bigr|\ge s .
\]
The probability of this last event, without conditioning on
the hypotheses, is at most $(8q^3+4q^2)/K$.
\end{lemma}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,font=\small,
 markpoint/.style={circle,fill,inner sep=1.55pt}]
\draw[fill=black!10,draw=none] (5.95,-.37) rectangle (7.15,.37);
\draw[thick] (0,0) -- (11.6,0);
\node[markpoint,label=above:$y$] (y) at (0,0) {};
\node[markpoint,label=above:$x$] (x) at (11.6,0) {};
\node[markpoint,label=above:$u$] (u) at (6.55,0) {};
\node[markpoint,label=above:{$z\in X$}] (z) at (9.35,0) {};
\draw (5.95,-.12) -- (5.95,.12);
\draw (7.15,-.12) -- (7.15,.12);
\draw[<->] (0,-.68) -- node[fill=white]{$j$} (6.55,-.68);
\draw[<->] (6.55,-.68) -- node[fill=white]{$|d-i-j|$} (9.35,-.68);
\draw[<->] (0,1.22) -- node[fill=white]{$d-i$} (9.35,1.22);
\draw[<->] (9.35,1.22) -- node[fill=white]{$\le i$} (11.6,1.22);
\node[anchor=north] at (5.8,-1.05)
  {$x,y\in B_j(u)\subseteq B_{d-s}(z)$};
\end{tikzpicture}
\caption{A shortest path with an exceptional vertex $z$. The shaded
interval supplies $s$ choices of $u$. The vertex $z$ may also lie in
that interval or to the left of $u$; the absolute value covers both
orders.}
\label{fig:ball}
\end{figure}

\begin{proof}
Use a path witnessing the hypothesis, and choose a vertex $u$ at each
of the $s$ distances
\[
      \left\lceil\frac d2\right\rceil\le j\le
                 \left\lceil\frac d2\right\rceil+s-1
\]
from $y$ along the path. Since $\lfloor d/2\rfloor\ge4s-1$,
the largest such $j$ is at most $d-3s$. In particular all the
vertices exist. Also $\dist(u,x)\le d-j\le\lfloor d/2\rfloor
\le d-3s$, where the last inequality uses $d\ge6s$. Thus $u\in Z$.
Both endpoints belong to $B_j(u)$ since $d-j\le j$.

We next bound the radius needed to cover $B_j(u)$ from $z$. On a
shortest path the distance between two vertices is the difference of
their positions in absolute value. Since $d-i\ge d-h=\lfloor d/2\rfloor+1
\ge4s$ and $2j\le d+2s-1$, we obtain
\begin{align*}
 j+\dist(u,z)&=\max\{d-i,\,2j-(d-i)\}\\
             &\le\max\{d-s,\,d+2s-1-4s\}=d-s .
\end{align*}
Consequently $B_j(u)\subseteq B_{d-s}(z)$, as in Figure~\ref{fig:ball}.
Since $z\in X$, the ball $B_j(u)$ has weight at most $Kpn$, so
$D_u$ contains it. The $s$ choices of $u$ are distinct.

For the probability bound, apply Markov's inequality to the number of
sets $D_u$ containing both endpoints. Independence gives
\begin{align*}
 \Prob\bigl\{|\{u\in Z:x,y\in D_u\}|\ge s\bigr\}
 &\le\frac1s\sum_{u\in Z}\left(\frac{w(D_u)}n\right)^2\\
 &\le \frac{w(Z)}s(Kp)^2
 \le\frac{8q^3+4q^2}{K}.
\end{align*}
The second inequality uses $w_u\ge1$; the last uses
Lemma~\ref{lem:sparse} and $np^2/s=q$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:separation}]
Take $X$ from \eqref{eq:cuts}. Exclude failure of the first assertion,
the exceptional event in Lemma~\ref{lem:intersection}, and the event
of at least $s$ common balls in Lemma~\ref{lem:midpoint}. Their total
probability is at most
\[
 \frac{8q}K+4qp+\frac1K+\frac{8q^3+4q^2}K=O(q^3p^{1/10}).
\]
For any remaining pair a single shortest path violating the second
assertion would give the excluded common balls. This proves the
assertion for all shortest paths simultaneously.
\end{proof}

\section{Two disjoint contributions to the deficit}\label{sec:forest}

Assume \eqref{eq:small}, and take $s,q,X$ as in the separation lemma.
For $y\in X$, call $x$ \emph{good for $y$} if the two assertions of the
lemma hold for $(x,y)$. Let $g_y$ be the weight of these starting
points. Then
\begin{equation}\label{eq:good}
           \sum_{y\in X}w_yg_y\ge n^2\bigl(1-O(q^3p^{1/10})\bigr).
\end{equation}

Fix such a destination $y$. At each vertex other than $y$, choose one
neighbor a step closer to $y$. The choices give a shortest-path tree:
the distance to $y$ decreases at every step and all paths end at $y$.
On the paths from good starting points keep the vertices at distances
$d-i$ from $y$ for $s\le i\le h$ and the tree edges between consecutive
such levels. Denote this forest by $\mathcal F_y$. Each path visits
every retained level since its length exceeds $d-s$. Its retained
vertices all lie outside $X$, regardless of the choices at ties.

For $z\in\mathcal F_y$ let $i(z)=d-\dist(z,y)$ and let $M_z$ be the
weight of good starting points whose paths contain $z$. Each component
has its root at level $h$ and its leaves at level $s$. The masses at
level $s$ add up the tree to the masses at all higher levels.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,
 dot/.style={circle,fill,inner sep=1.6pt}]
\draw[fill=black!7,draw=none] (3,-1.32) rectangle (9.75,1.32);
\node at (6.4,1.68) {retained vertices outside $X$};
\node[dot,label=below:{$y\in X$}] (y) at (.35,0) {};
\node[dot,label=below:{$h$}] (h) at (3.35,0) {};
\node[dot,label=below:{$z$}] (z) at (6,0) {};
\node[dot,label=above:{$s$}] (s1) at (9.35,.86) {};
\node[dot,label=below:{$s$}] (s2) at (9.35,-.86) {};
\node[dot,label=right:{$x\in X$}] (x) at (11.55,.86) {};
\node[dot,label=right:{$x'\in X$}] (xx) at (11.55,-.86) {};
\draw[<-] (y)--node[above]{$d-h$} (h);
\draw[<-,thick] (h)--(z);
\draw[<-,thick] (z)--(s1);
\draw[<-,thick] (z)--(s2);
\draw[<-] (s1)--node[above]{$\le s$}(x);
\draw[<-] (s2)--node[below]{$\le s$}(xx);
\end{tikzpicture}
\caption{Two paths to $y$, drawn as segments that can span several
edges. The labels $s$ and $h$ are levels. The first shared vertex $z$
charges the pair $x,x'$ through their short route via $z$; its own
deficit to $y$ charges the different pair $z,y$.}
\label{fig:forest}
\end{figure}

\subsection{Shared portions of paths}

A vertex at level $i$ is within $i$ steps of each starting point
whose path contains it. The remaining shared levels must be counted
with decreasing total allowance: charging $d-2i$ anew at each shared
vertex would overcount even one pair of starting points.

\begin{lemma}\label{lem:shared}
For every fixed $y\in X$,
\[
 \Delta_{XX}:=\frac12\sum_{x,x'\in X}w_xw_{x'}\delta(x,x')
       \ \ge\ \sum_{z\in\mathcal F_y} c_{i(z)}M_z^2 .
\]
\end{lemma}
\begin{proof}
Expand each square as a sum over ordered pairs of good starting
points, allowing $x=x'$. If their retained paths first share a
vertex $z$ at level $i$, the tree forces a common continuation
through exactly the levels $i,\ldots,h$. Their distance is at most
$2i$ by the route through $z$ (Figure~\ref{fig:forest}). The total
coefficient of $w_xw_{x'}$ in the expansion is therefore
\[
             \sum_{j=i}^h c_j=\frac{d-2i}{2}
                         \le \frac{\delta(x,x')}2
\]
by \eqref{eq:telescope}. A pair not sharing any retained vertex has
coefficient zero. Every good starting point belongs to $X$, which
proves the bound.
\end{proof}

\subsection{The internal vertices}

For the same $y$, each retained vertex $z$ has weight at least one
and deficit $i(z)$ to $y$. Count it once, even if many paths use it:
\[
       \sum_{z\notin X}w_z\delta(z,y)
               \ge \sum_{z\in\mathcal F_y} i(z).
\]
The distinction between this sum and the one in
Lemma~\ref{lem:shared} is expressed by
\begin{equation}\label{eq:disjoint}
 \Delta\ge
 \underbrace{\frac12\sum_{x,x'\in X}w_xw_{x'}\delta(x,x')}_{\text{both ends in }X}
  +\underbrace{\sum_{y\in X,\ z\notin X} w_yw_z\delta(z,y)}_{\text{exactly one end in }X}.
\end{equation}
There is no factor $1/2$ in the crossing sum: it takes just one order
for each crossing pair. Multiply Lemma~\ref{lem:shared} by $w_y/n$
and sum over $y\in X$. Its left side is at most $\Delta_{XX}$
since $w(X)\le n$. Multiply the internal-vertex inequality by $w_y$
and sum without dividing by $n$. Substitution into
\eqref{eq:disjoint} gives
\begin{equation}\label{eq:combined}
 \Delta\ge \frac1n\sum_{y\in X}w_y
        \sum_{z\in\mathcal F_y}\bigl(n i(z)+c_{i(z)} M_z^2\bigr).
\end{equation}

\begin{proposition}\label{prop:truncated}
For $d'=d-2(s-1)$, the deficit in \eqref{eq:small} satisfies
\[
       \Delta\ge n^{3/2} C_{d'}\bigl(1-O(q^3p^{1/10})\bigr).
\]
\end{proposition}

\begin{proof}
Reindex a retained level $i$ by $i'=i-(s-1)$. The top becomes
$h'=h-(s-1)=\lfloor(d'-1)/2\rfloor$ and its coefficient remains
$d'/2-h'=d/2-h$. All the other coefficients remain one. Since
$8s-2\le d$, we have $d'\ge6s\ge6$.

Give each vertex mass $M_z/\sqrt n$. For each component the new levels
and masses form a branch for $d'$. The corresponding summands in
\eqref{eq:combined} total at least $n(A+E)$, since replacing $i$ by
$i'$ only lowers the first term. By \eqref{eq:branch} this is at
least $nC_{d'}$ times the new root mass. The sum of the new root
masses is $g_y/\sqrt n$, also when the forest is empty. Hence
\[
          \Delta\ge\frac{C_{d'}}{\sqrt n}\sum_{y\in X}w_yg_y .
\]
Apply \eqref{eq:good}.
\end{proof}

\section{The size of optimal branches}\label{sec:size}

Two uses of the minimizer require estimates independent of the
diameter. To restore the missing levels in
Proposition~\ref{prop:truncated}, we need the mass carried at the
root. To make a graph out of many copies of a branch, we must also
bound the number of vertices in each copy. The bounds for the
unit-coefficient problem have a counterpart in
\cite[Lemma~6.1]{Tree}. Here we use a comparison with two branches
obtained by duplicating the common path above the first split.

Fix a branch attaining $C_d$, scaled so that $A=E$. Constants in
$\asymp$ and in the estimates below are absolute.

\begin{lemma}\label{lem:sibling}
If a vertex at level $i$ has a sibling, its mass $u$ satisfies
\[
                        u^2\ge\frac{i+1}{4}.
\]
\end{lemma}

\begin{proof}
Transfer the entire mass below the vertex to one leaf below a sibling.
First keep the shape, temporarily allowing zero masses. Write $t_z$
for the change in the mass below any vertex $z$. The exact change in
energy is
\[
       2\sum_z c_{i(z)}m_z t_z+\sum_z c_{i(z)}t_z^2.
\]
The first sum vanishes. In fact the original leaf masses minimize
energy at their fixed total and are all positive. Multiplying the
transfer by a real number sufficiently close to zero, of either sign,
gives a feasible variation at fixed total. The derivative at zero
must vanish.

At a level $j\le i$, the decreases on the emptied side are nonnegative
in absolute value and sum to $u$, so their squares sum to at most
$u^2$. On the receiving side exactly one vertex gains $u$. Above
level $i$ the masses do not change. Since $c_j\le1$, the second sum
is at most $2iu^2$.

Now delete the empty subtree. Its parent retains at least one child,
and every remaining leaf is still at level one. The deletion does
not change the new energy, but saves at least $1+\cdots+i$ in $A$.
The resulting branch has the original total mass, so optimality gives
\[
           2iu^2\ge\frac{i(i+1)}2.\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:root}
The optimal root mass satisfies $m\asymp\sqrt d$.
\end{lemma}

\begin{proof}
Every branch contains a path through all levels. Thus
$A\ge h(h+1)/2$, and $C_dm=A+E$ with
$C_d\le2d^{3/2}$ gives $m\ge c\sqrt d$ for an absolute $c>0$.

For the upper bound, follow the unique chain from the root until
the first vertex having at least two children. If there is no such
vertex above level $\lceil h/2\rceil$, each of the levels
$\lceil h/2\rceil,\ldots,h$ carries all of $m$ on one vertex.
Since $c_i\ge1/2$,
\[
                   C_dm\ge E\ge hm^2/4.
\]
This gives $m=O(\sqrt d)$ by \eqref{eq:scale}.

Otherwise let the first split be at level $j>\lceil h/2\rceil$.
Separate one child, of mass $u$, from the other children, of combined
mass $v=m-u$. Each group contains a child with a sibling at level
$j-1$, so Lemma~\ref{lem:sibling} gives $u,v\ge\sqrt j/2$.
Make two branches by giving each group its own copy of the chain
from level $j$ through level $h$, including the split vertex.
The sum of their costs $A+E$ is at least $C_du+C_dv=C_dm$.
At every duplicated level $i$ the change in the sum of costs is
\[
              i+c_i\bigl(u^2+v^2-(u+v)^2\bigr)
                        =i-2c_iuv\le h-uv .
\]
No other level changes. Since the total change is nonnegative,
$uv\le h$. The lower bounds on $u$ and $v$ now give
$u,v\le2h/\sqrt j=O(\sqrt d)$, proving the result in this case too.
\end{proof}

\begin{corollary}\label{cor:size}
Every vertex of level $i$ in an optimal branch has mass at least
$c_*\sqrt i$ for an absolute $c_*>0$. Such a branch has $O(d)$
vertices.
\end{corollary}
\begin{proof}
From a vertex with no sibling, pass to its parent, which carries
the same mass. Repeat until reaching the root or a vertex with a
sibling. The final level is at least $i$, so
Lemmas~\ref{lem:root} and~\ref{lem:sibling} give the first assertion.
Each level has total mass $m=O(\sqrt d)$, hence at most
$O(\sqrt{d/i})$ vertices. Their number in all levels is
$O(\sqrt d\sum_{i=1}^h i^{-1/2})=O(d)$.
\end{proof}

\subsection{Restoring the omitted levels}

The reindexing in Section~\ref{sec:forest} reduced the height by $s-1$.
It is enough to put back these levels at the root, where their cost
per unit mass is controlled by Lemma~\ref{lem:root}.

\begin{lemma}\label{lem:restore}
If $s\ge1$ and $8s-2\le d$, then for $d'=d-2(s-1)$ we have
\[
               C_d\le C_{d'}+O\bigl((s-1)\sqrt d\bigr).
\]
\end{lemma}
\begin{proof}
When $s=1$ the two constants coincide. Otherwise take an optimum for
$d'$ of root mass $m'$ and add a chain of $s-1$ ancestors above the
root. Each adds at most $h+(m')^2$ to the cost. The old top coefficient
may change from $1/2$ to $1$, which adds at most $(m')^2/2$. Therefore
\[
 C_d\le C_{d'}+\frac{(s-1)(h+(m')^2)+(m')^2/2}{m'}.
\]
Since $2(s-1)\le d/4$, we have $3d/4\le d'\le d$, and
Lemma~\ref{lem:root} gives $m'\asymp\sqrt d$. This proves the estimate.
\end{proof}

\begin{proof}[Proof of \eqref{eq:lower}]
By \eqref{eq:scale} we may assume \eqref{eq:small}. Choose
\[
               s=\lceil dp^{1/40}\rceil,\qquad q=d/s .
\]
Take $p^{1/40}\le1/16$. If $6\le d<16$ then $s=1$, while for
$d\ge16$ we have $8s-2\le d/2+6\le d$. Thus the separation lemma
applies even when no level can be omitted. The two errors obey
\[
         q^3p^{1/10}\le p^{1/40},
             \qquad (s-1)\sqrt d\le d^{3/2}p^{1/40}.
\]
Apply Proposition~\ref{prop:truncated}, use $C_{d'}=O(d^{3/2})$ for
its error, and then apply Lemma~\ref{lem:restore}. This yields
\[
         \Delta\ge n^{3/2}\bigl(C_d-O(d^{3/2}p^{1/40})\bigr).
         \qedhere
\]
\end{proof}

\section{Matching constructions}\label{sec:construction}

Let $n$ now be an integer. Fix an optimal branch for $d$ of root mass
$m$, and let $a_*$ be its number of vertices. By Lemma~\ref{lem:root}
and Corollary~\ref{cor:size},
\[
                    m\asymp\sqrt d,\qquad a_*=O(d).
\]
Take $\ell$ disjoint copies, where $\ell$ is a nearest integer to
$\sqrt n/m$. The reason for this scale is that a mass $m_z$ represented
$M_z/\sqrt n$ in \eqref{eq:combined}. Each copy should therefore
receive about $\sqrt n\,m$ vertices. We have $\ell\asymp1/p$ and
$\ell\ge2$ for sufficiently small $p$.

\emph{Even diameter.} For $d=2r$ we have $h=r-1$. Join every root
by an edge to one new central vertex. A pendant vertex attached at
level one is then at distance $1+(h-1)+1=r$ from the center.

\emph{Odd diameter.} For $d=2r+1$ we have $h=r$. Form a clique on the
roots, with no additional vertex. A pendant vertex attached at level
one has distance $h=r$ to the root of its copy. Two such vertices
in different copies are $2r+1$ apart.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,dot/.style={circle,fill,inner sep=1.6pt},
 root/.style={circle,fill=white,draw,inner sep=2.3pt}]
\foreach \off/\kind in {0/0,6.85/1} {
  \begin{scope}[xshift=\off cm]
  \foreach \i/\angle in {1/90,2/210,3/330} {
    \node[root] (r\kind\i) at (\angle:.76) {};
    \node[dot] (a\kind\i) at (\angle:1.48) {};
    \draw (r\kind\i)--(a\kind\i);
    \foreach \t in {-12,12} {
      \node[dot] (p) at ({\angle+\t}:2.24) {};
      \draw (a\kind\i)--(p);
    }
  }
  \end{scope}
}
\node[dot] (c) at (0,0) {};
\foreach \i in {1,2,3} \draw (c)--(r0\i);
\draw (r11)--(r12)--(r13)--(r11);
\node at (0,-2.03) {One central vertex};
\node at (6.85,-2.03) {A clique on the roots};
\end{tikzpicture}
\caption{The two ways of joining three copies. Open circles are roots.
For the same copies, replacing the central vertex by a clique on the
roots shortens every path between copies by one.}
\label{fig:centers}
\end{figure}

\subsection{Rounding the masses}

Put $\eta=1$ if $d$ is even and $\eta=0$ otherwise. There remain
$P=n-\ell a_*-\eta$ vertices, all to be attached as pendant vertices.
The common multiplier taking branch masses to target numbers of
pendant vertices is
\begin{equation}\label{eq:multiplier}
        \frac P{\ell m}=\sqrt n\bigl(1+O(p)\bigr).
\end{equation}
Indeed, $\ell a_*=O(d/p)=O(np)$, and
$\ell m=\sqrt n+O(m)=\sqrt n(1+O(p))$.

Rounding separately at each level-one vertex could accumulate one
error per leaf of a subtree. Rounding successive partial sums instead
bounds the error by one for \emph{every} subtree.

\begin{lemma}\label{lem:round}
The $P$ pendant vertices can be allocated to level-one vertices so
that each such vertex receives at least one, and the number of pendant
vertices below every branch vertex $z$ differs from $Pm_z/(\ell m)$
by less than one.
\end{lemma}
\begin{proof}
List the level-one vertices in depth-first order, one copy after
another, and assign the vertex of mass $u$ a target $Pu/(\ell m)$.
The targets sum to the integer $P$. Write $B_j^*$ for the sum of the
first $j$ targets, starting from $B_0^*=0$, and give the $j$th vertex
$\lfloor B_j^*\rfloor-\lfloor B_{j-1}^*\rfloor$ pendants. This uses
all $P$. By Corollary~\ref{cor:size} and \eqref{eq:multiplier}, every
target is at least $c_*\sqrt n/2>2$ for sufficiently small $p$.

The descendants of any vertex form an interval in the list. On the
interval from $i+1$ to $j$ the discrepancy is
\[
   \bigl(\lfloor B_j^*\rfloor-B_j^*\bigr)
      -\bigl(\lfloor B_i^*\rfloor-B_i^*\bigr),
\]
whose absolute value is less than one. The target sum over the interval
equals $Pm_z/(\ell m)$ by additivity of the masses.
\end{proof}

Every copy now reaches full depth. In the even case of Figure~\ref{fig:centers}, distances through
the center are at most $2r$, with equality for pendant vertices in
different copies. In the odd case distances within copies are at most
$2r$ and those across copies at most $2r+1$, again with equality in
the latter bound for pendant vertices. Thus the diameter is exactly $d$.

\subsection{Measuring the deficit}

For odd diameter replace the central clique by a new auxiliary center
joined to every root by an edge of length $1/2$. The auxiliary vertex
carries no weight and is not counted in the order. This weighted-edge
tree preserves distances among all original vertices: a step between
roots becomes two half steps, and paths within a copy need not leave it.
For even diameter retain the original tree with its central vertex.
In both cases the edge above a branch vertex of level $i$ has length
$c_i$.

\begin{lemma}\label{lem:exact}
Let $n_z$ count the original vertices in the subtree below a branch
vertex $z$, including $z$ itself. Summing over branch vertices in all
copies, we have
\begin{equation}\label{eq:exact}
       \Delta=n\ell A+\sum_z c_{i(z)}n_z^2+P+\eta\,\frac{nd}{2}.
\end{equation}
\end{lemma}
\begin{proof}
An edge of length $c$ with $t$ original vertices below it separates
$t(n-t)$ unordered pairs, contributing $ct(n-t)$ to $W$. The sum of
the linear terms $cnt$ is $n$ times the sum of depths, because each
vertex is counted on its path to the center. A pendant vertex has
depth $d/2$, a level-$i$ vertex has depth $d/2-i$, and the actual
center, when present, has depth zero. The sum of depths is therefore
$nd/2-\ell A-\eta d/2$. The quadratic terms $ct^2$ sum to
$\sum_z c_{i(z)}n_z^2+P$, including one for each pendant edge.
Subtracting $W$ from $dn^2/2$ gives \eqref{eq:exact}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:upper}]
By Lemma~\ref{lem:round}, \eqref{eq:multiplier} and $a_*=O(d)$,
\[
 n_z=\frac P{\ell m}m_z+O(a_*)=\sqrt n\bigl(1+O(p)\bigr)m_z+O(d).
\]
The error includes the nonpendant vertices of that subtree. Across all
copies $\sum_z m_z=\ell hm$ and $\sum_z1=\ell a_*$. Expanding squares
and using $c_i\le1$ gives
\[
 \sum_z c_{i(z)}n_z^2
       = n\ell E+O\bigl(pn\ell E+d\sqrt n\,\ell hm+d^2\ell a_*\bigr).
\]
Here $A+E=m C_d=O(d^2)$, so the first error is $O(nd^2)$.
The second is $O(nd^2)$ since $\ell m=O(\sqrt n)$.
The third is $O(nd^2p)$ since $\ell a_*=O(np)$.
Equation~\eqref{eq:exact} now gives
\begin{align*}
 \Delta&=n\ell(A+E)+O(nd^2)\\
       &=n^{3/2}\frac{A+E}{m}+O(nd^2)
         =n^{3/2}C_d+O(nd^2),
\end{align*}
where the rounding of $\ell$ costs at most $n(A+E)/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:fixed}]
The two estimates of Theorem~\ref{thm:quant} bound the minimum deficit
between quantities differing from $C_dn^{3/2}$ by at most absolute
multiples of $(dn)^{3/2}p^{1/40}$ and $(dn)^{3/2}p$, respectively.
Both errors are $o((dn)^{3/2})$ when $d/n\to0$. For fixed $d$ the
difference is $o(n^{3/2})$, and the construction has the required form.
\end{proof}

\subsection{Comparison with the fixed-diameter tree problem}

For $d=2r$, reverse the levels of a skeleton in
\cite[Definition~10]{CJA}: their level $j$ is our $i=r-j$.
Their quantity $b(S)$ is then $A$, and every edge, including the
edge to the central vertex, has coefficient one. Their effective
resistance is precisely $R$. Their skeletons have one or two children
at every nonterminal vertex, so \eqref{eq:finite} gives
$C_{2r}\le2\sqrt{\mu_r}$.

To see the reverse inequality, fix $r\ge3$. For order $n$ and
diameter $2r$ the tree maximum in \cite[Theorem~11]{CJA} is
$rn^2-2\sqrt{\mu_r}\,n^{3/2}+O_r(n)$. The construction for
\eqref{eq:upper} is a tree of that same order and diameter with
$W=rn^2-C_{2r}n^{3/2}+O_r(n)$. Comparing, dividing by $n^{3/2}$
and letting $n$ tend to infinity gives $2\sqrt{\mu_r}\le C_{2r}$.
This comparison identifies the normalization; the estimates
\eqref{eq:lower} and \eqref{eq:upper} were obtained independently
of that tree theorem.

\section{The limiting coefficient}\label{sec:limit}

We evaluate the limit of $C_d/d^{3/2}$ using the splitting identity
of \cite[Lemma~5.2 and proof of Theorem~5.1]{Tree}. The continuous
height corresponding to our levels is
\[
                         T=h-1+c_h=d/2-1.
\]
Assign a vertex of level $i$ the interval $[i-1,i-1+c_i]$ of heights,
with constant mass $m_z$ on that interval. At height $t$ the cost
per unit height for a segment of mass $x>0$ is $t+x^2$. Its mass cost
integrates to $c_i x^2$, while the integral of its height cost is at
most $i$. Thus a lower bound on the integrated cost gives a lower
bound on $A+E$. For an upper bound we shall approximate a finite
continuous tree by discrete levels.

\subsection{The choice of a potential}

A primitive in $t$ of the cost is $t^2/2+tx^2$ plus a function of $x$.
Under $t\mapsto\lambda^2 t$ and $x\mapsto\lambda x$ the first two
terms scale by $\lambda^4$. Adding $-a_0x^4$ preserves that scaling.
At a split of mass $2u$ into $u,u$, the sum on the two children
minus the value on the parent is
\[
            t^2/2-2tu^2+14a_0u^4
              =\half(t-2u^2)^2+(14a_0-2)u^4.
\]
For a nonnegative difference that can vanish at a positive split,
we must take $a_0=1/7$. For this choice set
\[
           \GG(t,x)=\frac{t^2}{2}+tx^2-\frac{x^4}{7}.
\]
Expansion at unequal masses gives the identity
\begin{equation}\label{eq:quartic}
 \GG(t,u)+\GG(t,v)-\GG(t,u+v)
       =\frac12(t-2uv)^2+\frac47uv(u-v)^2.
\end{equation}
In particular the difference is nonnegative, with equality for
$u,v>0$ exactly at $u=v$ and $t=(u+v)^2/2$.

The quartic itself does not give a lower bound linear in the total
mass: at a fixed height its ratio to $x$ tends to $-\infty$.
We replace only the decreasing tail of this ratio. The replacement
must preserve both the sign in \eqref{eq:quartic} and a bound on
the increase of the potential along each segment.

\begin{lemma}\label{lem:potential}
Define
\[
 f(x)=\frac{\GG(1,x)}{x}=\frac1{2x}+x-\frac{x^3}{7},
 \qquad
 \alpha=\sqrt{\frac{7-\sqrt7}{6}},\quad
 \beta=\sqrt{\frac{7+\sqrt7}{6}},\quad K_0=f(\alpha).
\]
There is a continuous function $V(t,x)$ for $t\ge0$, $x>0$ with
$V(0,x)=0$ such that
\begin{align}
 V(t,x)&\ge K_0 x t^{3/2},\label{eq:linear}\\
 V(t,u+v)&\le V(t,u)+V(t,v) \qquad (u,v>0),\label{eq:sub}\\
 V(t_2,x)-V(t_1,x)&\le\int_{t_1}^{t_2}(t+x^2)\,dt
                           \qquad(0\le t_1\le t_2).\label{eq:der}
\end{align}
\end{lemma}

\begin{proof}
Differentiating gives $14x^2 f'(x)=-6x^4+14x^2-7$.
The function decreases on $(0,\alpha)$, increases on
$(\alpha,\beta)$ and decreases on $(\beta,\infty)$ to $-\infty$.
There is a unique $\gamma>\beta$ with $f(\gamma)=K_0$, and
$f(x)\ge K_0$ for $0<x\le\gamma$. For $t>0$ take
\[
 V(t,x)=
 \begin{cases}
  \GG(t,x), & 0<x\le\gamma\sqrt t,\\
  K_0xt^{3/2}, & x>\gamma\sqrt t.
 \end{cases}
\]
Since $\GG(t,x)=xt^{3/2} f(x/\sqrt t)$, the two pieces agree at
the cutoff and \eqref{eq:linear} holds. The linear piece tends to
zero at $t=0$ for fixed positive $x$. If $u+v\le\gamma\sqrt t$,
\eqref{eq:sub} is \eqref{eq:quartic}; for a larger sum it follows
by applying \eqref{eq:linear} to the two parts.

On the quartic piece the derivative in $t$ equals $t+x^2$. On the
linear piece put $\xi=x/\sqrt t$. Since $\alpha<1$ and
$(\alpha\beta)^2=7/6>1$, we have
$\xi>\gamma>\beta>1/\alpha>1$. The function $\xi+1/\xi$ is
increasing for $\xi>1$, and
\[
 \xi+\frac1\xi\ \ge\ \alpha+\frac1\alpha
       =\frac32 K_0.
\]
For the equality, subtract $\alpha+1/\alpha$ from
$3f(\alpha)/2$ to obtain $\alpha f'(\alpha)/2=0$.
Multiplication by $x\sqrt t$ gives
$t+x^2\ge(3/2)K_0x\sqrt t=\partial_t V(t,x)$.
Integrating on the two pieces, which meet at most once for fixed
$x$, proves \eqref{eq:der}.
\end{proof}

\begin{proposition}\label{prop:lowerlimit}
For every $d\ge6$ we have $C_d\ge K_0 T^{3/2}$.
\end{proposition}
\begin{proof}
Sum \eqref{eq:der} over the intervals assigned to the vertices of a
branch. At an internal level boundary, the upper potentials of the
children sum to at least the lower potential of their parent by
\eqref{eq:sub}, applied repeatedly if needed. All bottom potentials
vanish. The sum of the potential differences is therefore at least
$V(T,m)$. Since each interval contributes at most
$i(z)+c_{i(z)}m_z^2$ in integrated cost,
\[
 A+E\ge V(T,m)\ge K_0m T^{3/2}.
\]
Divide by $m$ and minimize.
\end{proof}

\subsection{Binary splits and the reverse inequality}

Equality in \eqref{eq:quartic} specifies both the masses and heights
of the splits. At unit height start with mass $\alpha$. When the
remaining height reaches half the square of the current mass, split
into two equal masses. Stop splitting after $J$ generations, where
$J$ is a positive integer, and continue to height zero with constant
masses. The split heights are
\[
       \tau_j=\frac{\alpha^2}{2\cdot4^j},\qquad 0\le j<J .
\]
In particular $\tau_0<1$. The ratio $1/4$ is forced by halving the
mass at each split (Figure~\ref{fig:binary}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,
  pt/.style={circle,fill,inner sep=1.6pt}]
\pgfmathsetmacro{\ha}{5*(7-sqrt(7))/12}
\pgfmathsetmacro{\hb}{\ha/4}
\draw[->] (-4.65,0) -- (-4.65,5.42) node[above]{$t$};
\foreach \y/\lab in {0/0,\hb/{\tau_1},\ha/{\tau_0},5/1} {
  \draw (-4.76,\y) node[left] {$\lab$}--(-4.54,\y);
  \draw[densely dotted] (-4.54,\y)--(3.65,\y);
}
\node[pt] (a) at (0,5) {};
\node[pt] (b) at (0,\ha) {};
\draw[thick] (a)--node[right]{$\alpha$}(b);
\foreach \j in {-1,1} {
  \node[pt] (c) at ({1.95*\j},\hb) {};
  \draw[thick] (b)--node[pos=.58,above]{$\alpha/2$}(c);
  \foreach \k in {-1,1} {
     \node[pt,label=below:{$\alpha/4$}] (d) at ({1.95*\j+.85*\k},0) {};
     \draw[thick] (c)--(d);
  }
}
\end{tikzpicture}
\caption{Two generations of equal splits. Vertical distance measures
height; the horizontal separation of the branches is for legibility.
The two split levels are $\tau_0=\alpha^2/2$ and
$\tau_1=\alpha^2/8$.}
\label{fig:binary}
\end{figure}

\begin{lemma}\label{lem:binary}
For each fixed $J$ there are branches for all sufficiently large $d$
of mass $\alpha\sqrt T$ with
\[
       \frac{A+E}{T^2}
       =K_0\alpha+\frac{\alpha^4}{7\cdot 8^J}+O_J(T^{-1}).
\]
\end{lemma}
\begin{proof}
Use the continuous tree above. The cost along each segment is the
increase of $\GG$ from the lower to the upper endpoint, since its
$t$-derivative equals $t+x^2$. The two child potentials sum to
the parent potential at every split by \eqref{eq:quartic}. Thus
the integrated cost is
\begin{align*}
  \GG(1,\alpha)-2^J\GG(0,\alpha/2^J)
      &=K_0\alpha+\frac{\alpha^4}{7\cdot8^J}.
\end{align*}

Divide the height intervals $[i-1,i-1+c_i]$ by $T$ to obtain a
partition of $[0,1]$ of mesh at most $1/T$. Move each split to the
nearest internal partition point. For fixed $J$ the finitely many
distinct split heights have positive minimum separation from each
other and from the endpoints, so for large $T$ their order is
unchanged. The intervals on which the allocation changes have total
length $O_J(1/T)$. At every height there are at most $2^J$ segments,
each of mass at most $\alpha$, so the integrated cost changes by
$O_J(1/T)$.

Assign one vertex to each segment on each partition interval, retaining
the ancestor relations across boundaries. Multiply all masses by
$\sqrt T$. This gives a branch: there is one root, and all final
segments reach level one. For a segment of unscaled mass $x$ the
normalized energy $c_i(\sqrt T x)^2/T^2$ is exactly the integral
of $x^2$ on the interval. On each full interval the normalized level
cost differs from the integral of height by
\[
        \frac{i}{T^2}-\int_{(i-1)/T}^{i/T} t\,dt=\frac1{2T^2}.
\]
There are at most $2^Jh$ such terms. On the possible half interval at
the top, both the normalized level cost and the height integral are
$O(1/T)$. Adding these errors gives the claimed estimate.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:growing}]
Divide the bound of Lemma~\ref{lem:binary} by $\alpha$ and use
\eqref{eq:branch}. For every fixed $J$,
\[
 K_0\le \liminf_{d\to\infty}\frac{C_d}{T^{3/2}}
       \le\limsup_{d\to\infty}\frac{C_d}{T^{3/2}}
       \le K_0+\frac{\alpha^3}{7\cdot8^J},
\]
where the lower bound is Proposition~\ref{prop:lowerlimit}.
Let $J$ tend to infinity. Since $T/d\to1/2$, we obtain
$C_d/d^{3/2}\to K_0/2^{3/2}$. The identity
$3K_0/2=\alpha+1/\alpha$ gives
\[
 \frac{K_0^2}{8}
   =\frac{\alpha^2+2+\alpha^{-2}}{18}
   =\frac{175-\sqrt7}{756},
 \qquad \alpha^{-2}=\frac{7+\sqrt7}{7}.
\]
The limit for the coefficient involves $d$ alone.
Theorem~\ref{thm:main} now gives the stated formula along every
sequence with $d\to\infty$ and $d/n\to0$.
\end{proof}

\section{Open problems}

For fixed $d$ and sufficiently large $n$, must every maximizer be
a tree for even $d$ and a clique-rooted tree for odd $d$? Even the
existence of a maximizer of the indicated type, as asked in
\cite[Conjecture~1]{CJA}, concerns the exact value of $M(n,d)$.

What is the next term after $-C_dn^{3/2}$ for fixed $d\ge6$? In
particular, does
\[
               \frac{dn^2/2-M(n,d)-C_dn^{3/2}}{n}
\]
have a finite limit? The construction gives an upper bound on this
quantity, but the estimate for arbitrary graphs does not give a
matching lower bound at this scale.

If $d/n\to\lambda$ for a fixed $0<\lambda<1$, does $M(n,d)/n^3$
have a limit depending only on $\lambda$, and what is its value?
In this range an error of order $nd^2$ need not be smaller than the
leading term.


\begin{thebibliography}{99}

\bibitem{Tree}
Anonymous, \emph{The maximum Wiener index of trees with prescribed
diameter: the sharp second-order constant}, unrefereed manuscript,
25 November 2026, Zenodo. \doi{10.5281/zenodo.24520149}.

\bibitem{Cambie}
S. Cambie, \emph{An asymptotic resolution of a problem of Plesn\'ik},
J. Combin. Theory Ser. B \textbf{145} (2020), 341--358.
\doi{10.1016/j.jctb.2020.06.003}.

\bibitem{CJA}
S. Cambie, J. Jooken and M. J. Nadjafi-Arani,
\emph{Maximum total distance under radius and diameter constraints:
algorithms, asymptotics, and structure}, preprint, 2026.
\arxiv{2611.41641}.

\bibitem{KST}
M. Knor, R. \v Skrekovski and A. Tepeh,
\emph{Selected topics on Wiener index},
Ars Math. Contemp. \textbf{24} (2024), no.~4, P4.07.
\doi{10.26493/1855-3974.3077.63a}.

\bibitem{Plesnik}
J. Plesn\'ik, \emph{On the sum of all distances in a graph or digraph},
J. Graph Theory \textbf{8} (1984), no.~1, 1--21.
\doi{10.1002/jgt.3190080102}.

\end{thebibliography}
\end{document}